\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Vertex connectivity of unit graphs of finite commutative rings of odd order},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}

\title{Vertex connectivity of unit graphs\\ of finite commutative rings of odd order}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The unit graph of a ring $R$ has vertex set $R$, and distinct $x,y$ are adjacent if $x+y$ is a unit. Alsaluli, Fakieh and Alashwali conjectured that for odd $n$ with least prime divisor $p$ the unit graph of $\Z/n\Z$ has vertex connectivity $(p-2)n/p$. We disprove both of their conjectures and determine the vertex connectivity for every finite commutative ring in which $2$ is a unit. The results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
All rings are finite and commutative with $1\ne0$; for such a ring, $2$ is a unit if and only if $|R|$ is odd. The \emph{unit graph} $G(R)$ has vertex set $R$, and distinct $x,y$ are adjacent if $x+y\in R^\times$. Its vertex connectivity $\kappa(G(R))$ is the least number of vertices whose removal leaves a disconnected graph (when $2\in R^\times$ the graph is not complete, so such sets exist). Alsaluli, Fakieh and Alashwali~\cite{afa} computed $\kappa(G(\Z_n))$ when $n$ has two distinct prime divisors, both odd, and stated two conjectures~\cite[Section~6]{afa}: if $2\ne p_1<p_2<\dots<p_k$ are primes, then
\begin{itemize}
\item[I.] $\kappa(G(\Z_n))=(p_1-2)\prod_{i\ge2}p_i$ for $n=p_1p_2\cdots p_k$;
\item[II.] $\kappa(G(\Z_n))=(p_1-2)p_1^{r_1-1}\prod_{i\ge2}p_i^{r_i}$ for $n=p_1^{r_1}p_2^{r_2}\cdots p_k^{r_k}$.
\end{itemize}
Both right-hand sides equal $(p_1-2)n/p_1$.

Both conjectures fail for a simple reason: if $x$ is a unit, then $x+x=2x$ is a unit, so $x$ has degree $\varphi(n)-1$, where $\varphi$ is Euler's function; hence $\kappa\le\varphi(n)-1$. For $n=2431=11\cdot13\cdot17$ this gives $\kappa\le1919<1989$, so conjecture~I is false. For $n=25025=5^2\cdot7\cdot11\cdot13$ it gives $\kappa\le14399<15015$, so conjecture~II is false also for non-squarefree $n$. The correct value is given by the following theorem.

\begin{theorem}\label{main}
Let $R$ be a finite commutative ring with $2\in R^\times$, with maximal ideals $\mathfrak m_1,\dots,\mathfrak m_s$ and $q_i=|R/\mathfrak m_i|$. Then
\[\kappa(G(R))=\min_{\emptyset\ne T\subseteq\{1,\dots,s\}}\frac{|R|}{\prod_{i\in T}q_i}\Bigl(\prod_{i\in T}(q_i-1)-1\Bigr).\]
\end{theorem}

\begin{corollary}
For odd $n>1$,\quad $\kappa(G(\Z_n))=\min\{\frac nd(\varphi(d)-1): d>1 \text{ a squarefree divisor of } n\}$.
\end{corollary}

The term $d=p_1$ is the conjectured value $(p_1-2)n/p_1$ and the term $d=\mathrm{rad}(n)$ is $\varphi(n)-n/\mathrm{rad}(n)$. So the conjectured value is always an upper bound, and it is correct exactly when the minimum is attained at $d=p_1$. A direct computation shows that $2431$ is the smallest odd $n$ for which it is wrong, and $25025$ the smallest such $n$ that is not squarefree. For $n=25025$ the minimum is attained at $d=5005$ and equals $14395$, which is below the minimum degree $14399$.

\begin{remark}
$G(R)$ without regard to loops is the addition Cayley graph of the additive group of $R$ with connection set $R^\times$. Grynkiewicz, Lev and Serra~\cite[Corollary~3]{gls} showed that for such a graph with $S$ a proper subset of $G$ and $S\cap 2G\ne\emptyset$ one has $\kappa=\min\{|S+H|-|H|: H\le G,\ S+H\ne G\}$. Theorem~\ref{main} can also be derived from this by evaluating the minimum over additive subgroups. The proof below is direct and does not use~\cite{gls}.
\end{remark}

\section{Cross-agreeing families}
In extremal combinatorics the families below are called cross-intersecting families of integer sequences, or vectors. When all alphabets have the same size $q$ and $\alpha=\beta=1$, the lemma says $|A|+|C|\le 1+q^k-(q-1)^k$; this is a theorem of Frankl, Liu, Wang and Yang~\cite{flwy}, whose paper also announces a similar inequality for generalized integer sequences (we have not seen its full text). Upper bounds for the product $|A|\,|C|$ are due to Borg~\cite{borg} and to Pach and Tardos~\cite{pt}. We need alphabets of different sizes, and we give the short proof of a weighted form.

Let $K_1,\dots,K_k$ be finite sets with $|K_i|=q_i\ge2$. Call $A,C\subseteq\prod K_i$ \emph{cross-agreeing} if every $a\in A$ and $c\in C$ satisfy $a_i=c_i$ for some $i$. For $T\subseteq\{1,\dots,k\}$ put $N_T=\prod_{i\notin T}q_i$, $Q_T=\prod_{i\in T}q_i$ and $P_T=\prod_{i\in T}(q_i-1)$, and for $\alpha,\beta\ge0$ let
\[v_T(\alpha,\beta)=N_T\max\{\alpha+\beta(Q_T-P_T),\ \beta+\alpha(Q_T-P_T)\}.\]

\begin{lemma}\label{cross}
If $A,C$ are nonempty and cross-agreeing, then $\alpha|A|+\beta|C|\le\max_{T\ne\emptyset}v_T(\alpha,\beta)$.
\end{lemma}
\begin{proof}
Induction on $k$; for $k=0$ there are no nonempty cross-agreeing families. Let $k\ge1$. For a tail $y\in K_2\times\dots\times K_k$ let $\mu_A(y)$ be the number of $s\in K_1$ with $(s,y)\in A$, and let $A_j=\{y:\mu_A(y)>j\}$ for $j\ge0$; define $C_j$ likewise. Then $|A|=\sum_{j=0}^{q_1-1}|A_j|$, and $A_i,C_j$ are cross-agreeing when $(i,j)\ne(0,0)$: given $y\in A_i$ and $z\in C_j$ one can complete them with different first coordinates.

\emph{Case 1: $A_1,C_1\ne\emptyset$.} Let $\sigma$ swap $0$ and $1$ and fix every $j\ge2$. Then $\alpha|A|+\beta|C|=\sum_{j=0}^{q_1-1}(\alpha|A_j|+\beta|C_{\sigma j}|)$. Each summand is at most $F$, the bound of the lemma for the sets $K_2,\dots,K_k$: apply induction to $(A_0,C_1)$, to $(A_1,C_0)$, and for $j\ge2$ use $A_j\subseteq A_1$, $C_j\subseteq C_1$. And $q_1F$ is the largest value of $v_T$ over nonempty $T\subseteq\{2,\dots,k\}$.

\emph{Case 2: $A_1=\emptyset$} (the case $C_1=\emptyset$ is symmetric). Now $|A|=|A_0|$ and $|C|\le|C_0|+(q_1-1)|C_1|\le M+(q_1-1)|C_1|$, where $M=q_2\cdots q_k$. If $C_1=\emptyset$, then $\alpha|A|+\beta|C|\le(\alpha+\beta)M=v_{\{1\}}(\alpha,\beta)$. Otherwise induction for $(A_0,C_1)$ with weights $\alpha$ and $\beta(q_1-1)$ gives a nonempty $T\subseteq\{2,\dots,k\}$ with
\[\alpha|A|+\beta|C|\le\beta M+N\max\{\alpha+\beta(q_1-1)x,\ \beta(q_1-1)+\alpha x\},\]
where $N=M/Q_T$ and $x=Q_T-P_T\ge1$. We compare this with $v_{T\cup\{1\}}(\alpha,\beta)$, which equals $N\max\{\alpha+\beta y,\ \beta+\alpha y\}$ with $y=q_1Q_T-(q_1-1)P_T=Q_T+(q_1-1)x$. Note $\beta M=N\beta Q_T$. If the first term of the inner maximum is at least the second, then $\beta Q_T+\alpha+\beta(q_1-1)x=\alpha+\beta y$. If the second is strictly larger, then $(x-1)(\alpha-\beta(q_1-1))>0$, so $\alpha>\beta(q_1-1)\ge\beta$, and
\[\beta+\alpha y-\bigl(\beta Q_T+\beta(q_1-1)+\alpha x\bigr)=\alpha\bigl(Q_T+(q_1-2)x\bigr)-\beta\bigl(Q_T+q_1-2\bigr)\ge0.\qedhere\]
\end{proof}

\section{Proof of Theorem~\ref{main}}
Let $J=\bigcap\mathfrak m_i$, so $R/J\cong\prod_i R/\mathfrak m_i$, and write $x_i$ for the image of $x$ in $R/\mathfrak m_i$. Then $x+y$ is a unit if and only if $x_i+y_i\ne0$ for all $i$.

\emph{Upper bound.} Let $T\ne\emptyset$, $A=\{x: x_i=1 \text{ for all } i\in T\}$ and $B=\{x: x_i=-1\text{ for some } i\in T\}$. Both are nonempty, and they are disjoint because $1\ne-1$ in each $R/\mathfrak m_i$. No vertex of $A$ is adjacent to a vertex of $B$. So removing $R\setminus(A\cup B)$ disconnects the graph, and
\[|R\setminus(A\cup B)|=|J|\,N_T\bigl(Q_T-1-(Q_T-P_T)\bigr)=|J|\,N_T(P_T-1).\]

\emph{Lower bound.} Let $X$ be a set of vertices whose removal disconnects $G(R)$, let $A$ be one component of the rest and $B$ the union of the others. No sum $a+b$ with $a\in A$, $b\in B$ is a unit, so the images of $A$ and of $-B$ in $\prod R/\mathfrak m_i$ are cross-agreeing. Lemma~\ref{cross} with $\alpha=\beta=1$ gives a nonempty $T$ with
\[|A|+|B|\le|J|\,N_T(1+Q_T-P_T).\]
Hence $|X|=|R|-|A|-|B|\ge|J|\,N_T(Q_T-1-Q_T+P_T)=|J|\,N_T(P_T-1)$. Since $|J|N_T=|R|/Q_T$, this proves the theorem. \qed

\section{Formal verification}
Theorem~\ref{main} and both disproofs are verified in Lean~4 (v4.36.0) with Mathlib (v4.36.0); the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are \texttt{UnitConn.lean} (Lemma~\ref{cross}), \texttt{UnitConnRing.lean} and \texttt{Check/UnitConn.lean} in the directory \texttt{Proofs/} of the repository below, at the commit shown.
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{ab835de34f2f64eba54f5f14e35f0f87ebf4be32}
\end{center}
The exported theorems are:
\begin{itemize}
\item \texttt{UnitConn.vertex\_connectivity} (Theorem~\ref{main}, as the two inequalities);
\item \texttt{UnitConn.not\_conjectureI} and \texttt{UnitConn.not\_conjectureII} (the two counterexamples).
\end{itemize}

\end{document}